\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,enumitem,xcolor}
\usepackage{booktabs,tabularx,array,graphicx,placeins}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\hypersetup{pdftitle={Bit retrieval on a quantum path in linear evolution time},pdfauthor={Saman Farhat}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\renewcommand{\thetheorem}{\arabic{section}.\arabic{theorem}}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ii}{\mathrm i}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\calT}{\mathcal T}
\newcommand{\ad}{\operatorname{ad}}
\setlist[enumerate]{itemsep=2pt,topsep=4pt}
\graphicspath{{figure/}}

\renewcommand{\theequation}{\arabic{section}.\arabic{equation}}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Bit retrieval on a quantum path}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Bit retrieval on a quantum path in linear evolution time},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Bit retrieval on a quantum path in linear evolution time}{Saman Farhat}

\begin{abstract}
A particle makes a continuous-time quantum walk on a path of $N$ edges with fixed nearest-neighbor coupling scale $a>0$. Sites $1,\ldots,N$ store bits. Each position measurement permits a local read and leaves the particle at the observed site. We choose each wait from the distance to a requested address. From any starting site this rule retrieves the bit with probability one in $O(N/a)$ expected evolution time and $O(\log(N+1))$ expected measurements, without any stored summary. The expected square root of the remaining distance decreases by at least a fixed fraction per step, even at an endpoint. For a start at site $N$ and fixed error $0\le\delta<1/2$, the worst mean sum of waits over strings and addresses is at least $(1-2\delta-o(1))N/a$. This lower bound allows a classical or quantum summary prepared before the address arrives, provided its size, including any accessible correlated reference, is sublinear in $N$.

\end{abstract}
\section{Introduction}
Suppose we look for a particle at a given site on a path and find it one site away. How long should we wait before looking again? How should the wait change if the particle is still at the far end of the path?

We ask this question for a path that stores a string of bits. One end carries a marker, and each remaining site holds one bit. A particle starts at the opposite end. Given an address, a controller must return the bit stored there. Each position measurement tells the controller where the particle is. The controller can read the bit there and, if it continues, must resume from that site. Between observations the particle makes a continuous-time quantum walk, with fixed couplings between neighbors independent of the bits. The controller can choose when to look. We count the sum of the waits as evolution time and the number of observations separately.

Our rule uses the distance to the requested site. Write $N$ for the number of edges and $a>0$ for the coupling scale. At distance $d\ge16$ we wait $d/(4a)$, and at smaller positive distances we wait $1/(64a)$. On observing the target we read its bit and stop. From any starting site the rule succeeds with probability one. Its mean evolution time is at most a constant times $N/a$, and its mean number of measurements at most a constant times $\log(N+1)$. At any fixed positive error below one half we can impose both bounds on every run by stopping when either budget would be exceeded.

Why should a wait proportional to the distance help when the particle can spread in either direction? Consider a step that changes a distance of four to three or five with equal probabilities. The mean distance is still four, but the mean square root is $(\sqrt3+\sqrt5)/2<2$. A walk on a finite path can also pass the target or reflect at an endpoint. Theorem~\ref{thm:contraction} shows that, even with these possibilities, our wait reduces the expected square root of the distance by a fixed fraction independent of the path, start and target.

The two endpoints matter in different ways. With the target to the right, the walk may start at the left endpoint itself. For the longer wait we keep that endpoint and extend the path indefinitely to the right. An identity on this half-line relates the mean displacement to the mean squared displacement, allowing us to account for reflection in the estimate. The right endpoint is at least $d$ edges away. Restoring it changes the estimate by less than the decrease we have obtained.

The rule relies on knowing where the particle is after a miss. A test that asks only whether the particle is at the target can leave the state spread over several sites after a miss~\cite{friedman}. Such a superposition gives no single site from which to choose the next wait. Wang et al.\ compare this test with tracking the entire position on a three-site ring~\cite{wang}. For complete measurements at equal intervals, Didi and Barkai derive a Markov chain in which the last observed site determines the next observation's distribution~\cite{didi}. We use this same position measurement and choose the interval afresh at each site.

Choosing a wait from the previous outcome is a form of feedback. With fixed dynamics, Pedersen et al.\ choose the next measurement time to maximize the chance of immediate success and also discuss steering through an intermediate outcome~\cite{fumes}. Here the quantity we control includes the distances left by \emph{all} outcomes. This lets us sum the costs up to the first observation of the target. Other forms of feedback allow changes to the couplings themselves, as in the continuously monitored walk of Candeloro et al.~\cite{feedback}.

It also matters where the next interval begins. Belan and Parfenyev show that a periodic schedule minimizes the mean time to detect decay in a model where each confirmation of survival restores the initial state and the survival probabilities multiply across intervals~\cite{belan}. Atia and Chakraborty analyze repeated trials from a prescribed initial state~\cite{atia2021}. Yin and Barkai study a monitored walk that restarts after a prescribed number of misses~\cite{yin2023}. Our controller must resume at the site it has just observed, however unfavorable that site may be.

There is a further distinction between observing a site and retrieving its bit. If the controller saves one bit before the query, it can answer one particular address immediately. What if it must be ready for \emph{every} address? We allow a classical or quantum summary and count any initially accessible memory correlated with it beyond shared, data-independent randomness. When the number of bits or qubits retained in this way grows sublinearly in $N$, the worst mean evolution time still grows at least linearly in $N$ at fixed coupling and fixed error below one half. This holds even for a controller that uses every bit it reads along the way.

To see why, give a decoder the summary and all the bits near the starting end. It can imitate the query up to the first observation in the distant part of the path. There it stops and guesses a fair bit before reading the site. If the nearest of these distant sites is $r$ edges away, the probability of observing any of them is at most $a/r$ times the mean evolution time. A short mean time would therefore let the decoder recover any one of the distant bits with little additional error. Nayak's entropy argument bounds the size of an encoding that permits such recovery~\cite{nayak}. Applying it with the nearby bits available to the decoder gives the finite bound in Corollary~\ref{cor:tradeoff}. The distinction between information saved before the query and information acquired during it is essential to this argument.

\section{The path and the access model}\label{sec:model}
\subsection{Motion and local reads}
Fix an integer $N\ge1$. Label the sites of a path with $N$ edges by $0,\ldots,N$. Site $0$ carries a fixed marker and site $j\ge1$ holds the bit $x_j$ of a string $x=(x_1,\ldots,x_N)$. The string remains fixed. On receiving an address $i\in\{1,\ldots,N\}$, the controller must return $x_i$. The particle starts at the known site $N$, so the controller may read $x_N$ at once.

The bits play no part in the motion. Write $\ket j$ for the $j$th unit coordinate vector in $\mathbb C^{N+1}$ and $\bra j$ for its conjugate transpose. Thus $\ket k\bra j$ maps $\ket j$ to $\ket k$ and annihilates the other basis vectors. The Hamiltonian, the matrix that generates the motion, couples each pair of neighbors with the same strength. We write $a>0$ for the known, data-independent scale of this coupling and take
\begin{equation}\label{eq:H}
 H_N=aG_N,\qquad
 G_N=\frac12\sum_{j=0}^{N-1}
 \bigl(\ket{j+1}\bra j+\ket j\bra{j+1}\bigr).
\end{equation}
Here $G_N$ is half the adjacency matrix of the path. A wait of duration $t\ge0$ corresponds to dimensionless time $z=at$. During this wait the position vector evolves by the unitary matrix $U_N(z)=e^{-\ii zG_N}$, where $\ii^2=-1$. Unitarity means that the evolution preserves inner products.

Starting from $\ket j$, the amplitude at site $k$ after the wait is the entry $U_N(z)_{kj}$. A \emph{complete position measurement} reports $k$ with probability $|U_N(z)_{kj}|^2$ and leaves the particle in state $\ket k$. The controller may read the bit or marker at $k$. If it continues, the next wait starts at $k$, even if the particle has passed the target. The controller can choose the duration of a wait and measure in the position basis. These are its only operations on the position.

\subsection{Information retained before the query}
Before the address is known, an encoder may retain information about $x$ in a register $Q$ of dimension $\dim Q\le2^s$, where $s\ge0$. For integer $s$, the register can hold $s$ classical bits or $s$ qubits, each qubit being a two-dimensional quantum system. The same encoding must serve every address. The budget covers all information about $x$ initially accessible outside the path.

The encoder and controller may share public randomness $W$ independent of $x$. We describe a quantum state by a density matrix, a positive semidefinite matrix of trace one. Given $x$ and $W=w$, write $\sigma_{x,w}^Q$ for the summary and $\omega_w$ for the initial workspace state, which depends only on $w$. We write $\otimes$ for the tensor product and require the joint state of the summary, position and workspace to have the form
\begin{equation}\label{eq:initial}
 \sigma_{x,w}^Q\otimes\ket N\bra N\otimes\omega_w.
\end{equation}
We call such a summary \emph{unassisted}. In \eqref{eq:initial} the controller can prepare the workspace separately from $Q$ using $w$ alone. If it has access to any reference register correlated with the summary beyond the public randomness, that register must be included in $Q$ and counted toward $s$.

Once the address arrives, the controller may use arbitrary workspace and fresh randomness. An operation on $Q$ and the workspace can yield a classical outcome while leaving a quantum state for later use. The recorded outcomes, observed sites and local reads form the classical history. From this history the controller may choose another wait or stop and return a bit. It fixes the duration before learning the next position. Conditional on that choice, the history and the current site, the next observation has the law given above. We allow the controller to adapt every decision in this way.

\subsection{Costs and conventions}
We count the number $M$ of position measurements and the total time the particle evolves. If $t_k$ is the wait before measurement $k$, the \emph{evolution time} is $\calT=\sum_{k=1}^{M}t_k$. Measurements, local reads, computation and preparation of the summary contribute zero to this time. A \emph{pathwise} cap $T$ requires $\calT\le T$ on every execution, including failures.

An answer must be produced after finitely many operations. Failure to answer counts as an error, and the cost of an infinite execution is the limit of the nonnegative sums over its finite prefixes. For $0\le\delta<1$, a protocol has error at most $\delta$ if it returns $x_i$ with probability at least $1-\delta$ for every $x,i$. An \emph{exact} protocol is correct whenever it answers. It terminates \emph{almost surely} if it finishes with probability one.

We write $\E$ for expectation and $\Prb$ for probability. Logarithms are natural unless we indicate base $2$. We round up with $\lceil\cdot\rceil$ and down with $\lfloor\cdot\rfloor$. In asymptotic estimates $O(\cdot)$ gives an upper bound up to a constant and $\Theta(\cdot)$ gives upper and lower bounds up to positive constants. A subscript $\delta$ allows dependence on the fixed error level. The condition $s=o(N)$ means $s(N)/N\to0$.

For vectors we use the inner product $\langle u,v\rangle=u^*v$, with $u^*$ the conjugate transpose, and the Euclidean norm. For operators we use the induced norm. We denote the identity by $I$, the diagonal matrix with entries $f(j)$ by $\operatorname{diag}(f)$ and the commutator of two operators by $[A,B]=AB-BA$.

\section{The policy and its guarantees}\label{sec:results}
\subsection{The distance rule}
At the current site $j$, first check whether $j=i$. If so, read $x_i$ and stop. Otherwise compute $d=|j-i|$ and wait for
\begin{equation}\label{eq:policy}
 t(d)=\frac1a\begin{cases}1/64,&1\le d\le15,\\ d/4,&d\ge16,
 \end{cases}
\end{equation}
then measure the position and apply the rule again. The controller reads no other bit. For fixed $i$ the observed sites form a Markov chain, meaning that the current site alone determines the distribution of the next site.

The two waits serve different purposes. At distance $d\ge16$ the distribution has time to spread on the scale of $d$. Within fifteen edges of the target we use the same short wait so that the same local estimate works at every site. This choice can require many measurements, as the calculations in Section~\ref{sec:numerics} show.

\begin{example}
Request $x_8$ on a path with $N=24$ edges. The initial distance is $d_0=|24-8|=16$, just large enough to give a wait of $4/a$. An observation at $8$ ends the query. An observation at $22$ leaves the particle only two sites closer, yet reduces the next wait to $1/(64a)$ (Fig.~\ref{fig:policy}).
\end{example}

\begin{figure}[htbp]
\centering
\includegraphics[width=.94\linewidth]{Fig1.pdf}
\caption{The distance rule for target $8$ (square) and coupling scale $a$. The ring marks the site from which the next wait begins. In (a) site $24$ is $16$ edges away, giving a wait of $4/a$. In (b) the first measurement has returned $22$. At distance $14$ the controller waits $1/(64a)$.}
\label{fig:policy}
\end{figure}
\FloatBarrier

\subsection{Uniform contraction of the square-root distance}
To measure progress toward site $i$, assign site $j$ the value $f_i(j)=\sqrt{|j-i|}$. We call $f_i$ the potential. It vanishes at $i$ and is at least one everywhere else. We will show that a single wait reduces its conditional mean by a fixed fraction, a property we call contraction. The estimate involves only the motion, so we may take $i=0$ as well. Put $\alpha=2^{-26}$ and $\rho=1-\alpha$.

\begin{theorem}[Square-root contraction]\label{thm:contraction}
For every $N\ge1$ and distinct sites $i,j\in\{0,\ldots,N\}$, set $d=|j-i|$ and $z=at(d)$. Then
\begin{equation}\label{eq:contraction}
 \sum_{k=0}^N |U_N(z)_{kj}|^2\sqrt{|k-i|}\le\rho\sqrt d.
\end{equation}
If $d\ge16$, the factor can be replaced by $1-2^{-12}$.
\end{theorem}
The average in \eqref{eq:contraction} includes every way of missing $i$, even a jump past it. The same factor works when $j$ is an endpoint or when $i$ is one. Section~\ref{sec:contraction} proves the estimate. We first derive its consequences for retrieval.

\subsection{Retrieval and resource bounds}
For the upper bounds we may start at any known site $j_0$. Write $d_0=|j_0-i|$. For the converse we return to the initial site $N$ in Section~\ref{sec:model}. Let $T_{\mathrm{opt},\delta}(N,s)$ be the infimum of pathwise time caps over protocols in that model with summary size at most $s$ and error at most $\delta$ for each $x,i$. To measure the worst mean cost, we instead take the expectation for each $x,i$ before taking the supremum over these pairs.

\begin{theorem}[Optimal time order with sublinear retained information]\label{thm:main}
The policy \eqref{eq:policy} uses no retained input summary. From any measured initial site at distance $d_0\ge1$, it returns the requested bit almost surely and
\begin{equation}\label{eq:meanmain}
 \E\calT\le\frac{2^{24}\sqrt{Nd_0}}a,
 \qquad \E M=O(1+\log d_0).
\end{equation}
Its classical controller uses $O(\log(N+1))$ bits of workspace. For every $0<\delta<1/2$, there is a version that stops when either of two explicit budgets is exhausted. It succeeds with probability at least $1-\delta$ and has simultaneous pathwise caps
\begin{equation}\label{eq:capmain}
 \calT=O\!\left(\frac Na\log\frac1\delta\right),\qquad
 M=O\!\left(\log(N+1)+\log\frac1\delta\right).
\end{equation}
This version uses $O(\log(N+1)+\log\log(2/\delta))$ controller bits. Both versions use an $(N+1)$-dimensional position register. If $d_0=0$, no evolution or position measurement is needed.

Conversely, in the retrieval model with initial site $N$, for every fixed $0<\delta<1/2$ and every $s=s(N)=o(N)$,
\begin{equation}\label{eq:optimal}
 T_{\mathrm{opt},\delta}(N,s)=\Theta_\delta(N/a),\qquad N\longrightarrow\infty.
\end{equation}
The infimum of the worst-input, worst-query \emph{mean} evolution time has the same order. The lower bound allows arbitrary query workspace and holds even for protocols that infer the requested bit before observing its site (Corollary~\ref{cor:tradeoff}).
\end{theorem}

Table~\ref{tab:resources} gives the bounds for a worst starting site. The optimality statement concerns evolution time at fixed positive error. We obtain upper bounds for the number of measurements and for the dependence of the budgets on $\delta$.

\begin{table}[htbp]
\centering\small
\caption{Resources for a path of $N$ edges with coupling scale $a$, uniformly over starting sites. The first rule runs until it observes the target. Its time and measurement bounds hold in expectation. For $0<\delta<1/2$ the second rule limits both costs on every run.}
\label{tab:resources}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule Quantity & Run until the target & Run with budgets\\\midrule
Success probability & $1$ & At least $1-\delta$\\
Evolution time & $\E\calT=O(N/a)$ & $\calT=O((N/a)\log(1/\delta))$\\
Measurements & $\E M=O(\log(N+1))$ & $M=O(\log(N+1)+\log(1/\delta))$\\
Classical workspace & $O(\log(N+1))$ bits & $O(\log(N+1)+\log\log(2/\delta))$ bits\\
Retained data summary & None & None\\
Position space & Dimension $N+1$ & Dimension $N+1$\\\bottomrule
\end{tabularx}
\end{table}
\FloatBarrier

\section{Time and measurement bounds}\label{sec:costs}
Consider the unrestricted rule with $d_0>0$. Write $J_0=j_0$ and let $J_k$ be the site observed at measurement $k$. Call the first observation of $i$ a hit and set $J_k=i$ thereafter. With $D_k=|J_k-i|$, the measurement count is $M=\min\{k\ge1:D_k=0\}$, taken to be infinite if there is no hit. Conditional on $J_k$, Theorem~\ref{thm:contraction} bounds the next expected potential by $\rho\sqrt{D_k}$ before a hit. After a hit both sides are zero. Iterating and using $\sqrt{D_k}\ge1$ on $\{M>k\}$ gives
\begin{equation}\label{eq:tailM}
 \E\sqrt{D_k}\le\rho^k\sqrt{d_0},\qquad
 \Prb(M>k)\le\min\{1,\rho^k\sqrt{d_0}\}.
\end{equation}
The probability of still waiting for a hit tends to zero. Thus the controller terminates almost surely, and its answer is exact because it reads the requested site. To compute $\E M$, sum the tail probabilities in \eqref{eq:tailM} over $k\ge0$. Bound each by one until $\rho^k\sqrt{d_0}\le1$ and sum the remaining geometric series to get
\[
 \E M\le\left\lceil\frac{\log\sqrt{d_0}}{-\log\rho}\right\rceil+\frac1{1-\rho}.
\]
Time requires a different sum. Set $t(0)=0$ after a hit. Both branches of \eqref{eq:policy} satisfy $t(d)\le d/(4a)$, whereas \eqref{eq:tailM} controls only the square root of $d$. Here the finite length of the path gives the comparison $D_k\le\sqrt N\sqrt{D_k}$. Since all terms are nonnegative, we may sum their expectations to obtain
\[
 \E\calT\le\frac1{4a}\sum_{k\ge0}\E D_k
 \le\frac{\sqrt N}{4a}\sum_{k\ge0}\E\sqrt{D_k}
 \le\frac{\sqrt{Nd_0}}{4a\alpha}.
\]
Substituting $\alpha=2^{-26}$ gives \eqref{eq:meanmain}. In particular, $d_0\le N$ yields a uniform mean bound from every site. We will use it again each time we start counting the cost from a new observation.

\subsection{Time and measurement budgets}
The mean bounds allow occasional long runs. To limit both costs on every execution, we keep two integer counters. Take one clock tick to last $\Delta=1/(64a)$. At distance $d>0$ the number of ticks per wait is
\begin{equation}\label{eq:ticks}
 q(d)=\begin{cases}1,&1\le d\le15,\\16d,&d\ge16.
 \end{cases}
\end{equation}
Let $C=\calT/\Delta$ count the ticks used by the unrestricted rule. We have $\E C\le2^{30}N$ and $q(d)\le16N$. At any observation before a hit, the conditional mean number of ticks still needed is also at most $2^{30}N$, since the rule continues from the site just observed.

\begin{lemma}[Time tail]\label{lem:timetail}
For every integer $k\ge1$,
\begin{equation}\label{eq:time-tail}
 \Prb\{C>k(2^{31}+16)N\}\le2^{-k}.
\end{equation}
\end{lemma}
\begin{proof}
Put $A=2^{31}N$ and divide an unrestricted run into blocks. Start a block at a measured site other than $i$. End it at the first hit or at the first measurement that brings the block's cost to at least $A$, whichever comes first. A final wait can add at most $16N$ ticks, so a block costs at most $A+16N$.

If the block ends without a hit, the run has spent at least $A$ ticks since the block began. Conditional on the history at its start, Markov's inequality bounds the probability of this event by the mean remaining cost divided by $A$, at most $2^{30}N/A=1/2$. This bound holds again at the start of every subsequent block. The probability of completing $k$ blocks without a hit is therefore at most $2^{-k}$. The event $C>k(A+16N)$ requires just such a sequence of blocks.
\end{proof}

For an integer $h\ge1$, allow a total failure probability of $2^{-h}$ and allocate half to each counter. Let $L$ be the address length in bits, $B_h$ the number of ticks available and $M_h$ the number of measurements allowed. Set
\begin{equation}\label{eq:budgets}
 L=\lceil\log_2(N+1)\rceil,\quad
 B_h=(h+1)(2^{31}+16)N,\quad
 M_h=2^{26}\bigl(h+1+\lceil L/2\rceil\bigr).
\end{equation}
Taking $k=h+1$ in \eqref{eq:time-tail} gives $\Prb(C>B_h)\le2^{-h-1}$. For the measurement count, \eqref{eq:tailM} gives
\[
 \Prb(M>M_h)\le\rho^{M_h}\sqrt N
 \le e^{-\alpha M_h}\sqrt N\le2^{-h-1},
\]
using $N\le2^L$ and $e^{-u}\le2^{-u}$ for $u\ge0$.

The controller records the current site $j$, the remaining ticks $b$ and the remaining measurements $r$. It checks the site first so that a hit on the last allowed measurement still succeeds.
\begin{enumerate}
\item Initialize $j=j_0$, $b=B_h$, $r=M_h$. In the retrieval model $j_0=N$.
\item If $j=i$, read and return $x_i$. If $r=0$, return failure.
\item Compute $d=|j-i|$ and $q=q(d)$ from \eqref{eq:ticks}. If $q>b$, return failure.
\item Set $b\leftarrow b-q$ and $r\leftarrow r-1$. Evolve for $q\Delta$, set $j$ to the measured site and return to step 2.
\end{enumerate}
Run the two versions with the same observations until the bounded one stops. If there are too few ticks for the next wait, the unrestricted run must spend more than $B_h$ ticks. If the last permitted measurement misses, the unrestricted run must use more than $M_h$ measurements. By the union bound, the total failure probability is at most $2^{-h-1}+2^{-h-1}=2^{-h}$. The counters enforce $\calT\le B_h\Delta$ and $M\le M_h$ even on failure. If a binary answer is required, the controller can return a fixed bit on failure. Setting $h=\lceil\log_2(1/\delta)\rceil$ proves \eqref{eq:capmain}.

\subsection{Space and timing descriptions}
The controller need never store the sequence of sites. An address or distance fits in $L$ bits, and a wait of $q\le16N$ ticks fits in $L+4$ bits. This gives the exact rule its $O(L)$ space bound. The bounded rule also computes \eqref{eq:budgets} from $N,h$. Its tick counter needs $O(L+\log(h+1))$ bits and its measurement counter $O(\log(L+h+1))$ bits, so $O(L+\log(h+1))$ bits suffice in all.

Count an elementary binary arithmetic or logical step as one \emph{bit operation}. The exact rule takes $O(L)$ bit operations per observation and hence $O(L^2)$ in expectation. Write $L_h=L+\lceil\log_2(h+1)\rceil+1$. Ordinary binary multiplication initializes the budgets in $O(L_h^2)$ bit operations. With at most $M_h=O(L+h)$ measurements, subsequent arithmetic costs $O((L+h)L_h)$ bit operations in total.

These counts cover the controller's arithmetic. The device supplies the time unit $1/(64a)$ and receives an integer tick count. A clock that counts down every tick may do additional work. The estimates exclude the clock, the implementation of the Hamiltonian and the measurements. The time in Theorem~\ref{thm:main} counts only the evolution.

\section{Proof of the uniform contraction}\label{sec:contraction}
We now prove Theorem~\ref{thm:contraction}. Orient the path so that the target lies to the right of the starting site, at distance $d$. For $d\ge16$ the two endpoints play different roles. The starting site may coincide with the left endpoint. We keep it in the calculation by studying the walk on the half-line $0,1,\ldots$. There an identity relates the mean displacement caused by the boundary to the second moment of the displacement. The right endpoint is at least $d$ edges away. We bound the effect of restoring it by estimating how much amplitude can reach it during the wait. For $d\le15$ we work directly on the finite path.

\subsection{Propagation and a polynomial bound}
We use a common notation for several paths. Let $\Lambda$ be a finite integer interval, the full line $\mathbb Z$, the half-line $\{0,1,\ldots\}$, or a disjoint union of such intervals. The space $\ell^2(\Lambda)$ consists of complex sequences $v=(v_j)_{j\in\Lambda}$ with $\sum_j |v_j|^2<\infty$. Write $G$ for the matrix with entry $1/2$ in both directions along each available edge and zero elsewhere. The coordinate operator $\mathsf X$ acts by $\mathsf X\ket j=j\ket j$ on site vectors and has domain $\{v:\sum_j j^2|v_j|^2<\infty\}$.

Write $X$ for the site observed in a unit state $\psi$. For a function $f$, the diagonal operator $f(\mathsf X)$ multiplies the $j$th coordinate by $f(j)$. Whenever $\E|f(X)|<\infty$, we have $\E f(X)=\sum_{j\in\Lambda}|\psi_j|^2 f(j)$. We can write this as $\langle\psi,f(\mathsf X)\psi\rangle$ when $f(\mathsf X)\psi$ is square-summable.

We need both an estimate at a particular distant site and a bound on how far one observation can take us on average. The latter will also be used in the time lower bound of Section~\ref{sec:lower}. Write $\sinh\theta=(e^\theta-e^{-\theta})/2$.

\begin{lemma}\label{lem:propagation}
For sites $u,v\in\Lambda$, dimensionless time $z\ge0$ and parameter $\theta>0$,
\begin{equation}\label{eq:propagation}
 |\bra u e^{-\ii zG}\ket v|\le e^{-\theta|u-v|+z\sinh\theta}.
\end{equation}
For an initial site $b\in\Lambda$, the measured coordinate satisfies
\begin{equation}\label{eq:displacement}
 \E(X-b)^2\le z^2,\qquad \E|X-b|\le z.
\end{equation}
\end{lemma}
\begin{proof}
Let $S$ shift a site vector one step to the right, sending it to zero if the edge is missing. Its adjoint $S^*$ shifts to the left under the same convention. Then $\|S\|\le1$ and $G=(S+S^*)/2$. To give extra weight to motion in one direction, introduce, for real $\lambda$,
\[
 G_\lambda=(e^\lambda S+e^{-\lambda}S^*)/2.
\]
On every path from $v$ to $u$, the number of right steps minus the number of left steps is $u-v$. Thus the weights introduced in each power of $G$ multiply its $(u,v)$ entry by the same factor $e^{\lambda(u-v)}$. Summing the absolutely convergent exponential series gives
\[
 \bra u e^{-\ii zG_\lambda}\ket v
 =e^{\lambda(u-v)}\bra u e^{-\ii zG}\ket v.
\]

To bound the left side, recall that the Hermitian part of an operator $A$ is $(A+A^*)/2$, the average of $A$ and its adjoint. For $A=-\ii G_\lambda$ this part is $\ii(S^*-S)\sinh\lambda/2$ and has norm at most $|\sinh\lambda|$. If $w(z)=e^{zA}w(0)$, differentiation gives
\[
 \frac{d}{dz}\|w(z)\|^2
 =\langle w(z),(A+A^*)w(z)\rangle
 \le 2|\sinh\lambda|\,\|w(z)\|^2.
\]
Hence $\|e^{-\ii zG_\lambda}\|\le e^{z|\sinh\lambda|}$. Take $\lambda=\theta$ for $u\ge v$ and $\lambda=-\theta$ otherwise. Dividing by $e^{\theta|u-v|}$ gives \eqref{eq:propagation}.

For the displacement, first work on a finite interval. Since $[\mathsf X,G]=(S-S^*)/2$, its norm is at most one. Differentiating $e^{-\ii(z-v)G}\mathsf X e^{-\ii vG}$ in $v$ and integrating gives
\[
 [\mathsf X,e^{-\ii zG}]
 =-\ii\int_0^z e^{-\ii(z-v)G}[\mathsf X,G]e^{-\ii vG}\,dv
\]
and unitarity bounds the norm of this integral by $z$. Applied to $\ket b$, the commutator is $(\mathsf X-bI)e^{-\ii zG}\ket b$, whose squared norm is $\E(X-b)^2$. This proves the first bound in \eqref{eq:displacement}. Cauchy--Schwarz gives the second.

For an infinite interval, cut the edges at the ends of a growing finite interval about $b$. Each fixed power of the generator applied to $\ket b$ eventually agrees with the uncut power, since a path of a given length can visit only finitely many sites. The generators all have norm at most one, so the exponential series gives entrywise convergence. On bounded time intervals the exponential bound in \eqref{eq:propagation} dominates the squared amplitudes even after multiplication by any fixed power of $|X-b|$. The moment estimates therefore pass to the limit.
\end{proof}

Suppose the target lies $d$ edges to the right. A displacement $Y$ leaves a potential of $\sqrt d\,\sqrt{|1-Y/d|}$. The absolute value matters for jumps past the target. We want one bound for both sides of the target, with a negative quadratic term to capture the decrease due to spreading. A fourth power suffices to cover large jumps.

\begin{lemma}[A polynomial upper bound]\label{lem:majorant}
For every $y\in\mathbb R$,
\begin{equation}\label{eq:majorant}
 \sqrt{|1-y|}\le1-\frac y2-\frac{y^2}{16}+\frac{y^4}{4}.
\end{equation}
\end{lemma}
\begin{proof}
First take $y\le1$. Concavity gives $\sqrt{1-y}\le1-y/2$, which suffices when $|y|\ge1/2$ because then $y^4/4-y^2/16\ge0$. For $|y|\le1/2$, rationalizing the difference gives
\[
 1-y/2-\sqrt{1-y}=\frac{y^2}{2(1+\sqrt{1-y})^2}\ge\frac{y^2}{16}.
\]
For $y\ge1$, the inequality $(y-2)^2\ge0$ gives $\sqrt{y-1}\le y/2$. It remains to check that $1-y-y^2/16+y^4/4\ge0$. On $[1,2]$ the tangent bound $y^4\ge4y-3$ leaves $1/4-y^2/16\ge0$. For $y\ge2$, use $y^4/4\ge y^2$ and $1-y+15y^2/16>0$.
\end{proof}

\subsection{The boundary behind the starting site}
Let $G_+$ denote the generator on $0,1,\ldots$. Starting at an integer $b\ge0$, write $Y=X-b$ for the displacement at time $z$ and $m_b(z)=\E Y$ for its mean, or drift. On the full line symmetry would make the drift zero. On the half-line we can account for it by measuring distance from the missing site $-1$. Indeed,
\[
 \E (X+1)^2=(b+1)^2+2(b+1)m_b(z)+\E Y^2.
\]
The left side has a constant second derivative. It therefore determines exactly how the drift and the second moment on the right vary together.

\begin{lemma}[Half-line moments]\label{lem:moments}
Let $c_0=3/4$ and $c_b=1/2$ for $b\ge1$. Then
\begin{equation}\label{eq:moments}
 \begin{split}
 m_b(z)&=\frac12\int_0^z(z-v)|\bra0 e^{-\ii vG_+}\ket b|^2\,dv\ge0,\\
 \E Y^2+2(b+1)m_b(z)&=c_bz^2,\\
 \E Y^4&\le\frac32z^2+\frac98z^4.
 \end{split}
\end{equation}
\end{lemma}
\begin{proof}
First work in finite dimensions. For a real function $g$ on the sites, the diagonal matrix $D=\operatorname{diag}(g)$ represents the observable whose value at site $j$ is $g(j)$. Starting at $b$, its mean at time $z$ is $\bra b e^{\ii zG}D e^{-\ii zG}\ket b$. Differentiating twice gives the expectation of the double commutator $-[G,[G,D]]$. We will justify the following half-line identities by first doing this calculation on a finite path.
\begin{equation}\label{eq:virial}
 -[G_+,[G_+,\mathsf X]]=\tfrac12\ket0\bra0,
 \qquad -[G_+,[G_+,(\mathsf X+I)^2]]=2I-2G_+^2.
\end{equation}
On $0,\ldots,K$ with $K\ge1$, write $G_K$ for the generator and $P_j=\ket j\bra j$ for the projection onto site $j$. Expand the double commutator as $2G_KDG_K-G_K^2D-DG_K^2$. Only two-step paths contribute. At $(j,j)$ we obtain $\tfrac12\sum_{|k-j|=1}(g(k)-g(j))$, with the sum over available neighbors. The only other possible entries are two sites apart. At $(j,j+2)$ the entry is $(2g(j+1)-g(j)-g(j+2))/4$. Substituting $g(j)=j$ and $g(j)=(j+1)^2$ yields
\begin{equation}\label{eq:finitevirial}
 \begin{split}
 -[G_K,[G_K,\mathsf X]]&=(P_0-P_K)/2,\\
 -[G_K,[G_K,(\mathsf X+I)^2]]&=2I-2G_K^2-(K+2)P_K.
 \end{split}
\end{equation}
Both first derivatives vanish at $z=0$, since the initial site vector is an eigenvector of each diagonal observable. Take expectations in \eqref{eq:finitevirial} and integrate twice before sending $K$ to infinity. For fixed $Z$, $0\le v\le Z$ and $K>b$, the expected value of $P_K$ is at most $e^{-2\theta(K-b)+2Z\sinh\theta}$ by \eqref{eq:propagation}, for any fixed $\theta>0$. Even the term with coefficient $K+2$ tends uniformly to zero. The convergence argument in Lemma~\ref{lem:propagation} applies to both coordinate moments. This proves \eqref{eq:virial} in the integrated form needed here.

The first identity gives the integral for $m_b(z)$ in \eqref{eq:moments}. In the second, $G_+^2$ commutes with the evolution, so its expectation stays at $\|G_+\ket b\|^2$. This is $1/4$ for $b=0$ and $1/2$ for $b\ge1$, according to the number of neighbors. The second derivative is therefore $2c_b$, giving
\[
 \E(X+1)^2=(b+1)^2+c_bz^2,
\]
and expansion about $b$ gives the claimed relation between $\E Y^2$ and $m_b(z)$.

For the fourth moment we start on the full line. Let $G_{\mathbb Z}$ be the generator there and write $\psi_\ell(z)=\bra\ell e^{-\ii zG_{\mathbb Z}}\ket0$ for the amplitude at $\ell\in\mathbb Z$ from the origin. In the Fourier representation, with frequency $\vartheta\in[-\pi,\pi]$, the two shifts multiply by $e^{\pm\ii\vartheta}$, so their average multiplies by $\cos\vartheta$. Fourier inversion and symmetry give
\[
 \psi_\ell(z)=\frac1{2\pi}\int_{-\pi}^{\pi}
 e^{-\ii z\cos\vartheta}e^{\ii\ell\vartheta}\,d\vartheta,
 \qquad \psi_{-\ell}(z)=\psi_\ell(z).
\]
Two derivatives in $\vartheta$ multiply the $\ell$th Fourier coefficient by $-\ell^2$. Parseval's identity equates the sum of the squared moduli of these new coefficients with the mean squared modulus of the derivative. After removing the factor $e^{-\ii z\cos\vartheta}$, the derivative is $\ii z\cos\vartheta-z^2\sin^2\vartheta$. Its real and imaginary parts contribute separately, giving
\begin{equation}\label{eq:fourthline}
 \begin{split}
 M_4(z):=\sum_{\ell\in\mathbb Z}\ell^4|\psi_\ell(z)|^2
 &=\frac1{2\pi}\int_{-\pi}^{\pi}
       \bigl(z^2\cos^2\vartheta+z^4\sin^4\vartheta\bigr)\,d\vartheta\\
 &=\frac{z^2}{2}+\frac{3z^4}{8}.
 \end{split}
\end{equation}
To obtain the half-line solution, we need the amplitude at the missing site $-1$ to vanish. Reflect the starting site $b$ across $-1$ to $-b-2$ and subtract the wave from this reflected source. For $k\ge0$ this gives
\begin{equation}\label{eq:image}
 \bra k e^{-\ii zG_+}\ket b=\psi_{k-b}(z)-\psi_{k+b+2}(z),\qquad k\ge0.
\end{equation}
At $z=0$ the difference is the Kronecker delta $\delta_{kb}$, equal to one at $k=b$ and zero elsewhere on the half-line. At $k=-1$ it vanishes for every $z$ by symmetry. Hence the difference satisfies the half-line evolution equation, including the equation at $0$. Uniqueness for a linear evolution with bounded generator proves \eqref{eq:image}.

Apply $|A-B|^2\le2|A|^2+2|B|^2$ to \eqref{eq:image} and sum with weight $(k-b)^4$. The original source contributes at most $2M_4(z)$. For the reflected source, put $\ell=k+b+2$. Then $\ell\ge b+2$ and $|k-b|\le\ell$, so symmetry gives
\[
 2\sum_{k\ge0}(k-b)^4|\psi_{k+b+2}(z)|^2
 \le2\sum_{\ell\ge b+2}\ell^4|\psi_\ell(z)|^2\le M_4(z).
\]
Adding the two contributions gives $\E Y^4\le3M_4(z)$. Substitution from \eqref{eq:fourthline} completes the proof.
\end{proof}

\begin{proposition}[Half-line contraction]\label{prop:half}
Start the half-line walk at an integer $b\ge0$. For target $b+d$, integer $d\ge8$, and time $z=d/4$,
\[
 \E\sqrt{|X-(b+d)|/d}\le1-3/8192.
\]
\end{proposition}
\begin{proof}
Set $m=m_b(d/4)$. In the polynomial bound of Lemma~\ref{lem:majorant}, substitute $y=Y/d$ and take expectations. The identity $\E Y^2=c_bz^2-2(b+1)m$ now lets us collect both contributions of the drift. With $z=d/4$, $c_b\ge1/2$ and the fourth-moment bound in \eqref{eq:moments}, we obtain
\begin{equation}\label{eq:halfbound}
 \begin{split}
 \E\sqrt{|1-Y/d|}
 &\le1-\frac{m}{2d}-\frac{\E Y^2}{16d^2}+\frac{\E Y^4}{4d^4}\\
 &\le1-\frac7{8192}+\frac3{128d^2}
    +m\left(\frac{b+1}{8d^2}-\frac1{2d}\right).
 \end{split}
\end{equation}
For $d\ge8$ the terms independent of $m$ sum to at most $1-1/2048$. This already suffices if $b+1\le4d$, since $m\ge0$ and its coefficient is nonpositive.

For $b+1>4d$ the coefficient is positive. But now $b\ge4d$, so little amplitude reaches site $0$ during the wait. In the integral for $m$ in \eqref{eq:moments}, apply \eqref{eq:propagation} with $\theta=\log2$ and $\sinh\theta=3/4$. Bounding the exponential by its value at the end of the interval gives
\[
 m\le\frac{z^2}{4}\,2^{-2b}e^{3z/2},\qquad z=d/4.
\]
Dropping $-m/(2d)$, we can bound the entire drift contribution in \eqref{eq:halfbound} by
\[
 \frac{b+1}{512}\,2^{-2b}e^{3d/8}
 \le\frac{4d+1}{512\,2^{7d}}
 \le\frac5{65536}<\frac1{8192}.
\]
The first inequality uses $e^{3/8}<2$ and the decrease of $(b+1)2^{-2b}$ for integers $b\ge0$. For the second, $(4d+1)2^{-7d}$ decreases for integers $d\ge1$. In either case at least $1/2048-1/8192=3/8192$ of the decrease remains.
\end{proof}

\subsection{The remote endpoint}
Reflecting $j\mapsto N-j$ preserves the path operator, so we can put the start at $b$ and the target at $b+d\le N$. To recover the finite path from the half-line, we cut the edge just beyond $N$. Even if the target is $N$ itself, this edge is at least $d$ steps from $b$.

\begin{lemma}\label{lem:remote}
Let $0\le b<b+d\le N$ be integer sites. Evolve from $b$ for dimensionless time $z=d/4$ on the finite path $0,\ldots,N$ and on the half-line $0,1,\ldots$. The two expected square-root distances to $b+d$, divided by $\sqrt d$, differ by at most $2^{-d-1}$.
\end{lemma}
\begin{proof}
Remove the edge $(N,N+1)$ from $G_+$ and call the resulting operator $G_D$. Both operators act on $\ell^2(\{0,1,\ldots\})$, but a walk from $b$ under $G_D$ stays in $0,\ldots,N$. Put $r=N-b\ge d$. For $v\ge0$ write
\[
 \psi(v)=e^{-\ii vG_+}\ket b,\qquad
 \chi(v)=e^{-\ii vG_D}\ket b,\qquad
 \psi_k(v)=\bra k\psi(v).
\]
At time $z$ abbreviate the two states by $\psi$ and $\chi$. Differentiating $e^{-\ii(z-v)G_D}\psi(v)$ in $v$ and integrating from $0$ to $z$ gives Duhamel's identity
\[
 \psi-\chi=-\ii\int_0^z e^{-\ii(z-v)G_D}(G_+-G_D)\psi(v)\,dv.
\]
The difference $G_+-G_D$ acts only on the amplitudes at $N$ and $N+1$. The evolution to its left preserves norms. Using \eqref{eq:propagation} at those two sites gives, for any $\theta>0$,
\begin{equation}\label{eq:duhamel}
 \begin{split}
 \|\psi-\chi\|
 &\le\frac12\int_0^z\sqrt{|\psi_N(v)|^2+|\psi_{N+1}(v)|^2}\,dv\\
 &\le\frac{e^{-\theta r+z\sinh\theta}}{\sqrt2\sinh\theta}.
 \end{split}
\end{equation}
A small difference in the state vectors alone would give little control over a potential that grows without bound on the half-line. Instead, let $F$ be diagonal with entries $\sqrt{|k-(b+d)|}$ and bound $\|F\psi\|$ and $\|F\chi\|$ separately. Each squared norm is the corresponding mean distance from $b+d$, at most $d+\E|X-b|\le d+z$ by \eqref{eq:displacement}. Writing the difference of expectations as $\langle\psi-\chi,F\psi\rangle+\langle F\chi,\psi-\chi\rangle$ and applying Cauchy--Schwarz gives
\[
 \frac{|\langle\psi,F\psi\rangle-\langle\chi,F\chi\rangle|}{\sqrt d}
 \le2\sqrt{1+z/d}\,\|\psi-\chi\|.
\]
Now take $\theta=\log8$, so $\sinh\theta=63/16$. With $r\ge d$ and $z=d/4$, \eqref{eq:duhamel} bounds the last expression by
\[
 \frac{16\sqrt{5/2}}{63}\,8^{-d}e^{63d/64}
 \le\frac12(3/8)^d\le2^{-d-1},
\]
where we used $e<3$ and $16\sqrt{5/2}/63<1/2$.
\end{proof}

For $d\ge16$ the change in the normalized expectation is at most $2^{-d-1}\le1/8192$. Combining Proposition~\ref{prop:half} with Lemma~\ref{lem:remote} gives a finite-path factor at most $1-3/8192+1/8192=1-2^{-12}$.

\subsection{Short distances}
It remains to treat $1\le d\le15$. The short wait has dimensionless duration $\nu=1/64$. Put $f(k)=\sqrt{|k-i|}$, $F=\operatorname{diag}(f)$ and let $X$ be the site observed after this wait from $j$. The expectation $\bra j e^{\ii\nu G_N}Fe^{-\ii\nu G_N}\ket j$ is even in $\nu$, since reversing the sign conjugates each amplitude.

The first possible change is therefore quadratic. It depends only on the differences between $f(j)$ and its neighbors. Denote their sum, the discrete Laplacian, by $\mathcal L f(j)=\sum_{|k-j|=1}(f(k)-f(j))$, summing over available neighbors. The diagonal calculation before \eqref{eq:finitevirial} gives $-[G_N,[G_N,F]]_{jj}=\mathcal Lf(j)/2$. Writing $\mathcal R$ for the remainder in the Taylor expansion, we obtain
\begin{equation}\label{eq:short}
 \E f(X)=f(j)+\frac{\nu^2}{4}\mathcal Lf(j)+\mathcal R.
\end{equation}
At an interior site different from $i$,
\[
 \mathcal Lf(j)=\sqrt{d-1}+\sqrt{d+1}-2\sqrt d
 \le-\frac1{4(d+1)^{3/2}}.
\]
For $d\ge2$, the middle expression equals
\[
 -\frac14\int_{-1}^1\frac{1-|u|}{(d+u)^{3/2}}\,du,
\]
and the weight $1-|u|$ integrates to one, while $d+u\le d+1$. At $d=1$ the difference is $\sqrt2-2$, which satisfies the same bound. At an endpoint the only neighbor is closer to $i$, so the difference is $-1/(\sqrt d+\sqrt{d-1})\le-1/(2\sqrt d)$. Thus $\mathcal L f(j)\le-1/256$ for all the distances under consideration.

We must bound the remainder independently of $N$, even though the largest entry of $F$ can grow with $N$. For this purpose we subtract $f(j)I$ from $F$. The subtraction leaves every commutator unchanged. Define the iterated commutators by $\ad_G^0(A)=A$ and $\ad_G^{n+1}(A)=[G,\ad_G^n(A)]$. We claim that for $n\ge1$,
\begin{equation}\label{eq:nested}
 |\ad_{G_N}^{n}(F)_{jj}|\le2^n\sqrt n.
\end{equation}
Indeed, the binomial expansion of the iterated commutator is
\[
 \ad_{G_N}^n(F)
 =\sum_{r=0}^n(-1)^r\binom nr G_N^{n-r}(F-f(j)I)G_N^r,
 \qquad \binom nr=\frac{n!}{r!(n-r)!}.
\]
A path contributing to the $(j,j)$ entry visits the intermediate site $k$ within $n$ steps of $j$. There $|f(k)-f(j)|\le\sqrt{|k-j|}\le\sqrt n$. Since the entries of $G_N$ are nonnegative and its row sums are at most one, the absolute diagonal entry of each matrix product is at most $\sqrt n(G_N^n)_{jj}\le\sqrt n$. Summing the binomial coefficients proves \eqref{eq:nested}.

The $n$th derivative at zero is $\ii^n\ad_{G_N}^n(F)_{jj}$. All odd derivatives at zero vanish, so
\[
 |\mathcal R|\le\sum_{n\ge4}\frac{(2\nu)^n\sqrt n}{n!}
 \le\frac{(2\nu)^4}{6}e^{2\nu}\le3\nu^4.
\]
Here $\sqrt n\le n$ and $(n-1)!\ge6(n-4)!$ for $n\ge4$, while $e^{1/32}\le32/31<9/8$. At $\nu=1/64$ the quadratic decrease in \eqref{eq:short} exceeds this bound on the remainder. In fact,
\[
 \E f(X)\le f(j)-\nu^2/1024+3\nu^4=f(j)-2^{-24}
 \le(1-2^{-26})f(j),
\]
where the last inequality uses $f(j)\le4$. The two distance ranges together prove Theorem~\ref{thm:contraction}.

\section{A lower bound with retained information}\label{sec:lower}
Our unrestricted rule answers the query as soon as the particle is observed at the requested site. A controller with a summary may answer earlier. We therefore ask how often any site in a distant part of the path is observed. If such observations are rare, the summary and the nearby bits must suffice to recover any one of the distant bits with small error. Throughout this section the particle starts at $N$.

\subsection{Probability of a distant observation}
Put $J_0=N$ and write $J_k$ for the site reported by measurement $k$. We say a set of sites is \emph{exposed} as soon as a measurement reports one of its sites, whether or not the controller then reads it.

\begin{lemma}[Adaptive exposure]\label{lem:exposure}
For an integer $1\le r\le N$, let $A_r$ be the event that the controller observes a site at distance at least $r$ from $N$. On each fixed input and query,
\begin{equation}\label{eq:exposure}
 \Prb(A_r)\le\min\{1,a\E\calT/r\}.
\end{equation}
\end{lemma}
\begin{proof}
Write $L_k=|J_k-J_{k-1}|$ for the length of the $k$th observed displacement. If the round never takes place, set $L_k=t_k=0$. The controller decides whether to take the next measurement and how long to wait before it learns the outcome. Thus \eqref{eq:displacement} in Lemma~\ref{lem:propagation} gives $\E[L_k\mid\text{history},t_k]\le at_k$. Taking expectations and summing nonnegative terms yields
\[
 \E\sum_{k\ge1}L_k\le a\E\sum_{k\ge1}t_k=a\E\calT.
\]
On $A_r$ the displacements up to the first such observation have total length at least $r$ by the triangle inequality. Consequently $r\Prb(A_r)\le\E\sum_k L_k$. This argument needs no bound on the number of observations.
\end{proof}

\subsection{Decoding before the first distant read}
Fix an integer $1\le r\le N-1$ and set $m=N-r$. Call $x_1,\ldots,x_m$ the protected prefix. We will simulate a query without ever reading these bits by stopping at the first observation in $\{0,\ldots,m\}$. Including the marker makes exposure precisely the event $A_r$. Before exposure all local reads come from the suffix $x_{m+1},\ldots,x_N$.

An encoding from which a decoder can recover any one specified bit is called a \emph{random-access code}. To quantify how much information our simulation needs, we use the entropy of a bit that equals one with probability $u$. In bits this is $h_2(u)=-u\log_2u-(1-u)\log_2(1-u)$ for $u\in[0,1]$, with $0\log_2 0=0$.

\begin{proposition}[Memory--exposure inequality]\label{prop:information}
Suppose the retrieval error is at most $\delta<1/2$ on every input and query. For $r,m$ as above, let $\eta\ge0$ be an upper bound on $\Prb(A_r)$ for every input and query. If $\delta+\eta/2<1/2$, then
\begin{equation}\label{eq:information}
 s\ge (N-r)\bigl[1-h_2(\delta+\eta/2)\bigr].
\end{equation}
\end{proposition}
\begin{proof}
First suppose there is a finite cap on the number of query operations. Replace any failure output by a fixed bit. This can only increase the chance of a correct answer. Choose the string uniformly, so its bits are independent and fair. Write $\mathbf X=(X_1,\ldots,X_m)$ for the random prefix and $\mathbf Y$ for the random suffix.

For each $i\le m$, give a decoder the actual summary $Q$, the suffix $\mathbf Y$ and the public randomness $W$. The decoder prepares the initial workspace from $W$ as in \eqref{eq:initial}. It performs the controller's operations on the summary and workspace. Whenever the controller chooses a wait, the decoder samples the next position from the transition law in Section~\ref{sec:model}. This law is independent of the stored string once the starting site and duration are fixed.

Up to exposure, $\mathbf Y$ supplies every local read, including the one available at time zero. Thus after each simulated operation the history has the same law as in the real query, and the conditional states of the summary and workspace agree. Induction gives agreement of the joint laws of the string and the history up to exposure or termination.

If the controller answers first, the decoder returns that bit. At the first protected observation the decoder stops before reading the site and returns an independent fair bit. Write $\widehat X_i$ for its answer and $A_r^c$ for the event of no exposure. Splitting the error by which event occurs first gives
\begin{equation}\label{eq:censor}
 \Prb(\widehat X_i\ne X_i)
 =\Prb(\text{real binary error}\cap A_r^c)+\tfrac12\Prb(A_r)
 \le\delta+\eta/2=:\epsilon.
\end{equation}
The fair guess has error exactly $1/2$ on exposure, regardless of which strings led to that observation. This is why \eqref{eq:censor} uses the unconditional exposure probability. Conditioning the whole argument on $A_r^c$ could destroy the uniform distribution of the prefix.

Write $\epsilon_i=\Prb(\widehat X_i\ne X_i)\le\epsilon<1/2$. We use the entropy argument for random-access codes of Nayak~\cite[Lemma~4.1 and Theorem~2.3]{nayak}, with classical information supplied to the decoder. For a density matrix $\sigma$, its entropy in bits is $\mathsf S(\sigma)=-\Tr(\sigma\log_2\sigma)$, where $\Tr$ denotes the trace and zero eigenvalues contribute zero. Equivalently, this is the entropy of the list of eigenvalues of $\sigma$.

For a classical string $U$, a quantum register $Q$ and classical side information $V$, write $I(U;Q\mid V)$ for their conditional mutual information. For each value of $V$, take the entropy of the average state of $Q$ and subtract the mean entropy of the states obtained by specifying $U$. Average this difference over $V$. Since each entropy lies between zero and $\log_2\dim Q$, we get $I(U;Q\mid V)\le s$.

Now let $B$ be a fair bit given $V$. A decoder using $Q,V$ returns a bit with average error $e$. Given its answer, the indicator of an error determines $B$, so at most $h_2(e)$ bits of uncertainty remain. This is the binary Fano inequality. Decoding cannot increase the information about $B$ available in $Q$ given $V$ (the data processing inequality). Starting from one bit of uncertainty, we therefore obtain $I(B;Q\mid V)\ge1-h_2(e)$.

Apply this estimate to $B=X_i$ with $V=(\mathbf Y,W,X_1,\ldots,X_{i-1})$. The bit is still fair, and ignoring the earlier bits gives a decoder with error $\epsilon_i$. The chain rule decomposes the information in the whole prefix into the successive contributions of its bits. In terms of the entropy differences above, this sum telescopes. Hence
\begin{equation}\label{eq:entropy}
 \begin{split}
 s&\ge I(\mathbf X;Q\mid\mathbf Y,W)\\
  &=\sum_{i=1}^m I(X_i;Q\mid\mathbf Y,W,X_1,\ldots,X_{i-1})\\
  &\ge\sum_{i=1}^m[1-h_2(\epsilon_i)]
   \ge m[1-h_2(\epsilon)].
 \end{split}
\end{equation}

The last inequality uses the increase of $h_2$ on $[0,1/2]$. Each summand concerns a different possible query on the same encoding. No decoder has to use one copy of $Q$ twice. The product assumption in \eqref{eq:initial} is essential here. Once $\mathbf Y,W$ are supplied, the decoder can start the simulation with $Q$ alone as its source of information about the prefix.

Finally, truncate an unrestricted protocol after $K$ query operations and give a fixed answer on unfinished runs. Truncation cannot increase exposure. It can lose a correct answer only on a run that would have produced one after operation $K$. For fixed $N$ the probability of this event tends to zero uniformly over the finitely many strings and addresses. Thus the truncated error is at most $\delta+\varepsilon_K$ with $\varepsilon_K\to0$. For large $K$ we still have $\delta+\varepsilon_K+\eta/2<1/2$. Apply \eqref{eq:entropy} and pass to the limit by continuity of $h_2$.
\end{proof}

\subsection{A finite-size memory--time bound}
For a given memory budget we can now read the argument in reverse. A small register $Q$ puts a lower bound on the decoder's error. If this exceeds the allowed retrieval error, the gap forces a positive probability of exposure and hence a positive mean evolution time. Write $v_+=\max\{v,0\}$ and let $h_2^{-1}:[0,1]\to[0,1/2]$ be the inverse of the increasing branch of binary entropy.

\begin{corollary}[Memory--time lower bound]\label{cor:tradeoff}
For $N\ge2$, consider any protocol with error at most $0\le\delta<1/2$ on every input and query. Let
\[
 \overline T=\sup_{x,i}\E_{x,i}\calT,
 \qquad \beta_{s,m}=h_2^{-1}\bigl((1-s/m)_+\bigr),\quad m\ge1,
\]
where $\E_{x,i}$ is expectation for the fixed input $x$ and query $i$. Then
\begin{equation}\label{eq:tradeoff}
 \overline T\ge\max_{1\le r\le N-1}
 \frac{2r}{a}\bigl(\beta_{s,N-r}-\delta\bigr)_+.
\end{equation}
The same lower bound holds for any pathwise time cap $T$.
\end{corollary}
\begin{proof}
Fix $r$ and put $m=N-r$. The term for this $r$ vanishes if $\beta_{s,m}\le\delta$. Otherwise $s<m$ and $h_2(\beta_{s,m})=1-s/m$. Suppose that
\[
 \overline T<\frac{2r}{a}(\beta_{s,m}-\delta).
\]
By Lemma~\ref{lem:exposure} we can take $\eta=a\overline T/r$ uniformly in $x,i$. Then $\delta+\eta/2<\beta_{s,m}\le1/2$. Proposition~\ref{prop:information} and strict monotonicity on the increasing branch give
\[
 s\ge m[1-h_2(\delta+\eta/2)]
   >m[1-h_2(\beta_{s,m})]=s,
\]
a contradiction. Maximizing over $r$ proves \eqref{eq:tradeoff}. Every pathwise cap $T$ is at least $\overline T$.
\end{proof}

Increasing $r$ puts the protected sites farther away but leaves fewer bits to encode. With no summary, $\beta_{0,N-r}=1/2$ for every $r$. Taking $r=N-1$ gives $\overline T\ge(1-2\delta)(N-1)/a$. For $N=1$ the sole bit can be read at the initial site.

When $s=o(N)$ we want the prefix to contain many more bits than the summary, yet occupy a vanishing fraction of the path. Choose
\[
 m=\left\lceil\sqrt{N(s+1)}\right\rceil,\qquad r=N-m.
\]
For all sufficiently large $N$ this choice is admissible. We have $m/N\to0$ and $s/m\to0$, so $r/N\to1$ and $\beta_{s,m}\to1/2$. Substituting in \eqref{eq:tradeoff} yields
\begin{equation}\label{eq:asymptotic-lower}
 \overline T\ge(1-2\delta-o(1))\,N/a.
\end{equation}
Here $o(1)$ tends to zero for fixed $\delta$ and the given sequence of summary sizes.

\subsection{The matching linear-time lower bound}
Fix $0<\delta<1/2$ and $s=o(N)$. Equation~\eqref{eq:asymptotic-lower} bounds the worst mean from below for every permitted protocol, and hence also bounds every pathwise cap. The budgeted rule of Section~\ref{sec:costs} attains a cap of order $N/a$ without a summary. This proves \eqref{eq:optimal} and the corresponding assertion for the infimum of worst mean times.

At $\delta=0$ the lower bound still applies to the worst mean time of an almost-surely terminating exact protocol. If the task instead requires an observed hit at $i<N$, then a hit with probability at least $p$ already implies $\E\calT\ge p(N-i)/a$ by Lemma~\ref{lem:exposure} with $r=N-i$. Such a hit prepares the state $\ket i$. Retrieving $x_i$ need not do so, which is why the converse for retrieval also needs the information bound.

\section{Finite-size evolution and measurement costs}\label{sec:numerics}
How expensive is the short wait? Consider a path with one edge and a target at the opposite site. Exponentiating the two-by-two matrix $G_1$ gives a hit probability of $\sin^2(1/128)$ in one wait of duration $1/(64a)$. Every miss leaves the particle at the starting site, so the number of trials until a hit has a geometric distribution with mean $1/\sin^2(1/128)$, about $16{,}384$.

On six larger paths we compare our distance rule, which we call feedback, with measurements at the fixed period $1/a$. Both rules start at $N$, aim at site $1$ and use the same Hamiltonian and complete position measurements. We compute the two means by solving linear systems.

For either rule let $z_j$ be the dimensionless wait at site $j$ other than the target. Make the target absorbing, so that a chain reaching it stays there. The other rows of the transition matrix $P$ are given by
\[
 P_{jk}=|U_N(z_j)_{kj}|^2.
\]
Delete the target row and column to form $P^\circ$. To see why the resulting linear systems have unique solutions, consider the number of measurements until a hit. Its mean is finite for feedback by Theorem~\ref{thm:main}.

For the fixed period $z_j=1$, every neighbor transition has positive probability. Indeed, the first-order term in the amplitude for a neighbor has magnitude $1/2$. Only odd powers of $G_N$ contribute, since each step changes the parity of the site index. The higher terms together have magnitude at most $\sinh(1)-1<1/2$ because $\|G_N\|\le1$. Thus from any site there is a positive probability of reaching the target within $N$ observations by successive neighbor moves. For a fixed finite path the minimum of these probabilities is positive. The chance of missing the target therefore decays geometrically in the number of blocks of $N$ observations.

For either rule the row sums of $(P^\circ)^k$ are the probabilities of still waiting for a hit after $k$ measurements. For each starting site the series of these probabilities equals the finite mean count. Thus $\sum_{k\ge0}(P^\circ)^k$ converges and is the inverse of $I-P^\circ$.

Let $\E_j$ denote expectation from site $j$. Collect $a\E_j\calT$ and $\E_j M$ over the non-target sites in vectors $\boldsymbol\tau$ and $\boldsymbol\mu$, respectively. Write $\boldsymbol z$ for the vector of waits and $\boldsymbol 1$ for the vector of ones. Conditioning on the next site gives
\[
 (I-P^\circ)\boldsymbol\tau=\boldsymbol z,\qquad
 (I-P^\circ)\boldsymbol\mu=\boldsymbol 1,
\]
where the first step costs $z_j$ units of dimensionless time and one measurement at site $j$. The supplied program constructs $P$ using the sine eigenvectors of the path and solves both systems in double precision. The residual in each entry is the difference between the two sides evaluated at the computed solution. Over the twelve combinations of rule and path length, the largest absolute residual was below $10^{-7}$. Table~\ref{tab:numerics} gives rounded estimates.

\begin{table}[htbp]
\centering\small
\caption{Mean costs of reaching site $1$ from site $N$ on a path with $N$ edges. Feedback chooses the wait from the observed distance. Its mean measurement count $\E M$ is shown in millions. Times are in units of $1/a$, rounded to the nearest integer. With the fixed wait $1/a$, the mean count equals $a\E\calT$.}
\label{tab:numerics}
\begin{tabular}{@{}rrrr@{}}
\toprule
$N$ & Feedback $a\E\calT$ & Feedback $\E M/10^6$ & Fixed $a\E\calT$\\\midrule
16 & 30720 & 1.9661 & 484 \\
32 & 27190 & 1.7233 & 1993 \\
64 & 27692 & 1.7233 & 8081 \\
128 & 28695 & 1.7234 & 32547 \\
256 & 30701 & 1.7234 & 130629 \\
512 & 34713 & 1.7234 & 523402 \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

For $N=16$, every starting site is within $15$ edges of site $1$. Each feedback wait then lasts $1/(64a)$, giving $a\E\calT=\E M/64$ before rounding. Among the six sizes in Table~\ref{tab:numerics}, $N=128$ is the first at which feedback uses less mean evolution time than the fixed period. It uses more measurements at every listed size. This comparison concerns only the two specified rules.

Suppose a measurement and its update together take at most $\ell$ additional time, the position stays at the measured site during that time, and there are no other delays. Elapsed time is then at most $\calT+\ell M$, with mean $O(N/a+\ell\log(N+1))$. For the bounded rule the additional time is at most $O(\ell[\log(N+1)+\log(1/\delta)])$ on every run. If the particle continues to evolve during a delay, the wait itself changes. Appendix~\ref{sec:timing} treats small errors of this kind.

\subsection{Reproducibility}\label{sec:reproducibility}
The supplement gives the linear systems, the Python program that solves them using NumPy and SciPy, and the archived software versions, sizes and residuals. A rerun reproduced the rounded entries in Table~\ref{tab:numerics}. The program also evaluates the contraction on a finite set of site pairs and checks the double commutators by integer arithmetic on small paths. The proofs in Sections~\ref{sec:contraction} and~\ref{sec:lower} establish the analytic estimates for arbitrary path lengths.

\section{Conclusion}
The distance rule reads only the requested bit. Its linear bound on mean evolution time at fixed coupling rests on two properties of the endpoints. A moment identity accounts for the boundary behind the start. The amplitude bound limits the effect of the boundary at or beyond the target during a single wait. The lower bound permits the controller to use every bit it reads. Even then, a sublinear summary leaves the same linear order for the worst mean time at fixed error below one half.

The measurement cost leaves room for improvement. From site $512$ to site $1$, feedback uses less mean evolution time than sampling at period $1/a$, yet needs more than three times as many measurements. Can one shorten the final approach while retaining a uniform one-step decrease on every finite path? A second question concerns memory. With a linear number of summary bits or qubits, how closely can a controller approach the bound in Corollary~\ref{cor:tradeoff}?

\appendix
\renewcommand{\thetheorem}{\Alph{section}.\arabic{theorem}}
\renewcommand{\theequation}{\Alph{section}.\arabic{equation}}
\section{A bound for small timing errors}\label{sec:timing}
If the particle continues to evolve while the controller is delayed, the next observation can have a different distribution. We show that the change in expected potential is at most the absolute change in dimensionless time. Recall the tick length $\Delta=1/(64a)$, the nominal charge $q=q(d)$ and the budgets $B_h,M_h$ from Section~\ref{sec:costs}. As before, $\alpha=2^{-26}$ and $\rho=1-\alpha$.

\begin{proposition}[Absolute timing tolerance]\label{prop:timing}
Let $\widetilde t$ be the actual duration of an interval whose nominal duration is $t(d)$. The actual wait can depend on the history and is selected before the outcome of the next complete position measurement. Evolution during the wait uses $H_N$. Suppose at each non-target site
\[
 |a\widetilde t-at(d)|\le2^{-27}=\alpha/2.
\]
Then \eqref{eq:contraction} holds with $\rho$ replaced by $1-\alpha/2$. Almost-sure exact completion, $O(N/a)$ expected evolution time and $O(\log(N+1))$ expected measurements remain valid. A bounded version has failure probability at most $2^{-h}$ using budgets $4B_h$ and $2M_h$, provided that each interval is charged $q+1$ ticks.
\end{proposition}
\begin{proof}
Let $F=\operatorname{diag}(\sqrt{|j-i|})$ and define $\Phi_j(z)=\bra j e^{\ii zG_N}Fe^{-\ii zG_N}\ket j$. This is the mean potential after a wait of dimensionless length $z$ from site $j$. Its derivative is the expectation of $\ii[G_N,F]$. Adjacent diagonal entries of $F$ differ by at most one, and each edge has weight $1/2$ in $G_N$. Thus the Hermitian matrix $\ii[G_N,F]$ has absolute row sums at most one and hence norm at most one. Integrating $|\Phi_j'(z)|\le1$ gives $|\Phi_j(z')-\Phi_j(z)|\le|z'-z|$. At distance $d\ge1$, Theorem~\ref{thm:contraction} therefore yields
\[
 \Phi_j(a\widetilde t)\le(1-\alpha)\sqrt d+\alpha/2
 \le(1-\alpha/2)\sqrt d.
\]
This estimate holds conditional on the history and the selected duration. Averaging over duration errors preserves it. The argument of Section~\ref{sec:costs} with contraction parameter $\alpha/2$ gives almost-sure exact retrieval and the stated mean measurement count.

Every actual wait is positive and lasts at most $(q+1)\Delta$. Since $q+1\le32d$, summing the contracted potential as in the proof of \eqref{eq:meanmain} bounds the conditional mean remaining charge from any site by $32N/(\alpha/2)=2^{32}N$ ticks. This gives the mean evolution-time bound even for errors that vary with the history.

Use the blocks of Lemma~\ref{lem:timetail} with threshold $2^{33}N$. A single charge is at most $16N+1\le64N$, so a block costs at most $(2^{33}+64)N$. The budget $4B_h$ covers $h+1$ such blocks. As before, the probability of exhausting this budget before a hit is at most $2^{-h-1}$. With $\alpha/2$ in place of $\alpha$, \eqref{eq:tailM} gives the same bound for exceeding $2M_h$ measurements. Using the stopping rule of Section~\ref{sec:costs} with the new charge and budgets, we may sum the two probabilities to obtain $2^{-h}$.
\end{proof}
The allowed error in physical time is $2^{-27}/a$, independent of the distance. For $t(d)=d/(4a)$ this corresponds to a relative error of at most $4\cdot2^{-27}/d$.

\section*{Supplementary material and data availability}
The numerical data, diagnostic program, validation record and supplementary methods are preserved with the extended project materials. The data supporting the finite-size comparison are also displayed in the article. The analytic conclusions follow from the proofs.
\bibliographystyle{plainnat}
\bibliography{shared/references}
\end{document}